\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=23mm,right=23mm,top=25mm,bottom=24mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,fancyhdr}
\usepackage{xcolor}
\definecolor{ink}{RGB}{24,58,85}
\definecolor{accent}{RGB}{0,106,102}
\usepackage[unicode=true,hypertexnames=false,colorlinks=true,linkcolor=accent,
            urlcolor=accent,citecolor=accent,bookmarksopen=true]{hyperref}
\hypersetup{
  pdftitle={Interpolation and Ramanujan-type supercongruences},
  pdfauthor={Zhi-Hong Sun},
  pdfsubject={Telescoping, polynomial interpolation, and harmonic sums}}
\title{Interpolation and Ramanujan-type supercongruences}
\author{Zhi-Hong Sun}
\date{}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}%
  \begin{center}
    {\LARGE\bfseries\color{ink}\@title\par}\vspace{6pt}
    {\normalsize\@author\par}
  \end{center}}
\makeatother
\renewenvironment{abstract}{\par\smallskip\centerline{\bfseries\abstractname}\par}{\par\medskip}
\newcommand{\tone}[1]{\color{#1}}
\newcommand{\marksec}[2]{\pdfbookmark[0]{#1. #2}{sec.#1}}
\newcommand{\anchorat}[1]{\raisebox{2\baselineskip}[0pt][0pt]{\hypertarget{paper.#1}{}}}
\newcommand{\gotoeq}[2]{\hyperlink{paper.#1}{#2}}
\newcommand{\numtag}[1]{\anchorat{eq.#1}\tag{#1}\label{eq:#1}}
\newcommand{\eqn}[1]{\gotoeq{eq.#1}{\textup{(#1)}}}
\newcommand{\source}[1]{\gotoeq{ref.#1}{\textup{[#1]}}}
\newcommand{\entry}[1]{\par\smallskip\noindent\anchorat{ref.#1}\textup{[#1]}\enspace}
\newcommand{\sect}[2]{\par\addvspace{5pt}\marksec{#1}{#2}\noindent
  {\Large\bfseries\tone{ink}#1\quad #2}\par\nobreak\vspace{3pt}}
\newcommand{\key}[1]{\par\addvspace{4pt}\noindent{\bfseries\tone{accent}#1}\enspace}
\newcommand{\eps}{\varepsilon}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\B}{\mathcal B}
\newcommand{\ba}[1]{\overline{#1}}
\newcommand{\Zp}{\mathbb Z_{(p)}}
\begin{document}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{4pt}
\maketitle
\begin{abstract}
\par Let $p>3$ be a prime. In this paper, we confirm Z.W. Sun's following conjectures:
\begin{align*}
 &\sum_{k=0}^{p-1}(5k+1)
 \frac{\binom{2k}k^2\binom{3k}k}{(-192)^k}
  \equiv \Big(\frac{-3}p\Big)  p+\frac53p^3U_{p-3}\pmod{p^4},
   \\&\sum_{k=0}^{p-1}(5k+1)
 \frac{\binom{2k}k^2\binom{4k}{2k}}{(-144)^k}
  \equiv \Big(\frac{-3}p\Big)  p+\frac52p^3U_{p-3}\pmod{p^4},
  \\&\sum_{k=0}^{p-1}(6k+1)
 \frac{\binom{2k}k^2\binom{3k}k}{216^k}
  \equiv\Big(\frac{-3}p\Big) p-\frac52p^3U_{p-3}\pmod{p^4},
  \\&\sum_{k=0}^{p-1}(11k+3)
 \frac{\binom{2k}k^2\binom{3k}k}{64^k}
  \equiv3p+\frac72p^4 B_{p-3}\pmod{p^5},
\end{align*}
where $(\frac ap)$ is the Legendre symbol and the sequence $\{U_n\}$ is given by
$$ U_{2n-1}=0,\quad U_0=1,\quad U_{2n}=-2\sum_{k=0}^{n-1}\binom{2n}{2k}U_{2k}.$$
\end{abstract}

\sect{0}{Introduction} Let \(p>3\) be a prime and put \(\eps=\bigl(\frac{-3}{p}\bigr)=\bigl(\frac p3\bigr)\). Define
\[
 a_k=\binom{2k}{k}^{\!2}\binom{3k}{k}=\frac{(2k)!(3k)!}{(k!)^5},\qquad
 b_k=\binom{2k}{k}^{\!2}\binom{4k}{2k}=\frac{(4k)!}{(k!)^4}.
\]
Let \(B_n\) denote the Bernoulli numbers. Set \(U_0=1\) and, for \(n\ge1\), let
\[
 U_{2n-1}=0,\qquad U_{2n}=-2\sum_{j=0}^{n-1}\binom{2n}{2j}U_{2j}.
\]
Then the following four supercongruences hold.
\begin{align}
 S_{-192}&:=\sum_{k=0}^{p-1}(5k+1)\frac{a_k}{(-192)^k}
  \equiv\eps p+\frac53p^3U_{p-3}\pmod{p^4},\numtag{1a}\\[2pt]
 S_{-144}&:=\sum_{k=0}^{p-1}(5k+1)\frac{b_k}{(-144)^k}
  \equiv\eps p+\frac52p^3U_{p-3}\pmod{p^4},\numtag{1b}\\[2pt]
 S_{216}&:=\sum_{k=0}^{p-1}(6k+1)\frac{a_k}{216^k}
  \equiv\eps p-\frac52p^3U_{p-3}\pmod{p^4},\numtag{1c}\\[2pt]
 S_{64}&:=\sum_{k=0}^{p-1}(11k+3)\frac{a_k}{64^k}
  \equiv3p+\frac72p^4 B_{p-3}\pmod{p^5}.\numtag{1d}
\end{align}
Congruences (1a) and (1c) were conjectured by Z.-W. Sun in \gotoeq{ref.1}{[1, Conjecture 5.6]}, while (1b) and (1d) were conjectured in \gotoeq{ref.1}{[1, Remark 5.2(i)]} and \gotoeq{ref.1}{[1, Conjecture 5.4(i)]}, respectively, in the case \(a=1\). A recent preprint by Pineda Montoya and
Men\dj{}u\v{s}i\'c \gotoeq{ref.7}{[7, Proposition~11.1]} also gives a proof of (1a) by a different method. In this paper, we present a unified elementary approach to these four supercongruences based on telescoping identities and polynomial interpolation.
For \(S_{-192}\), Guillera \source{2} gives a related Wilf--Zeilberger pair for the series
with argument \(-9/16\). For the conjecture on $S_{64}$ modulo $p^3$, see also \source{6}. For \(S_{64}\) modulo \(p\), see Feng and Hou \source{3}.
Section~15 describes the result modulo \(p^3\).
\par A difference identity and polynomial interpolation reduce each sum
to a finite calculation. The two sums with weight \(5k+1\) admit a joint proof.
Their cubic corrections and that of \(S_{216}\) depend on the same harmonic sum
at \(\lfloor p/3\rfloor\). For \(S_{64}\) a second interpolation gives a product
whose linear terms cancel. Congruence \eqn{1d} thus refines Qi's result
modulo \(p^3\) (\source{5}, Theorem~1.3).

\sect{1}{Interpolation of a difference identity}
Write \((a)_m=\prod_{i=0}^{m-1}(a+i)\), with \((a)_0=1\).
Suppose all roots of the polynomial \(M\) are simple. Divide \(N\) by \(M\) and interpolate the
remainder at these roots. With \(L\) the polynomial quotient we get
\[
 \frac{N(y)}{M(y)}=L(y)+\sum_{M(j)=0}\frac{N(j)}{M'(j)(y-j)}. \numtag{2}
\]
Let \(W\) be a rational function with at most simple poles satisfying
\(\gamma W(y+d)-W(y)=C N(y)/M(y)\). Write
\(\rho_j=\lim_{y\to j}(y-j)W(y)\).
If \(0,d,\ldots,md\) are roots of \(M\) and \(\rho_{(m+1)d}=0\), then
\[
 \rho_0=-C\sum_{i=0}^m\gamma^i\frac{N(id)}{M'(id)}. \numtag{3}
\]
Indeed, comparing the coefficients of \(1/(y-id)\) in \eqn{2} gives
\(\gamma\rho_{(i+1)d}-\rho_{id}=C N(id)/M'(id)\).
Multiply by \(\gamma^i\) and sum. The polynomial \(L\) contributes nothing.
This observation is needed for \eqn{1b}, where \(\deg N>\deg M\).

\sect{2}{Two telescoping identities with shift two}
\setlength{\abovedisplayskip}{5pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{5pt plus 1pt minus 2pt}
Let \(S^{(1)}=S_{-192}\) and \(S^{(2)}=S_{-144}\).
We give two triples \(T_n,G_n,F_n\), suppressing the index \(\nu\) within each calculation.

\key{The case \(\nu=1\).}Set
\begin{align*}
 T_n(y)&=\left(-\frac94\right)^n
 \frac{(\frac12-y)_n(\frac12+y)_n(\frac13)_n(\frac23)_n}
 {n!(1-y)_n(2+y)_{2n}},\\
 P(n,y)&=(5n+1)(2n+1)+2ny,\qquad
 Q_1(n,y)=16y(y+1)-(8y+4)n-8n^2,\\
 G_n(y)&=P(n,y)T_n(y),\qquad
 F_n(y)=\frac{n(n-y)Q_1(n,y)}{(n-y-\frac32)(n-y-\frac12)}T_n(y).
\end{align*}
Since \((2n+1)T_n(0)=a_n/(-192)^n\), we have \(S_{-192}=\sum_{n=0}^{p-1}G_n(0)\).
We claim that
\[
 \boxed{\frac{9y(y+1)}{(y+2)(y+3)}G_n(y+2)-G_n(y)=F_{n+1}(y)-F_n(y).}\numtag{4a}
\]
To verify it, divide by \(T_n(y)\) and clear denominators. With \(a=2n+2y+1\),
\(b=2n-2y-3\), \(c=2n+y+2\), expansion gives
\begin{align*}
 &36a(a+2)(n-y-1)(n-y)P(n,y+2)-4b(b+2)c(c+1)P(n,y)\\
 &\qquad=-ab(3n+1)(3n+2)Q_1(n+1,y)-16n(n-y)c(c+1)Q_1(n,y).
\end{align*}

\key{The case \(\nu=2\).}Now take
\[
 T_n(y)=\frac{(-4/9)^n(\frac12+y)_n(\frac12-y)_{2n}}{n!(1-y)_n(1+y)_n},
 \qquad G_n(y)=(5n+1-y)T_n(y).
\]
Since \(T_n(0)=b_n/(-144)^n\), we have \(S_{-144}=\sum_{n=0}^{p-1}G_n(0)\). Set
\[
 Q_2(n,y)=2y(y+1)+n(y+2)-n^2,\qquad
 E_n(y)=(2n-y-\tfrac32)(2n-y-\tfrac12),
\]
\[
 F_n(y)=T_n(y)\frac{9n(n-y)Q_2(n,y)}{E_n(y)(n+1+y)}.
\]
The key rational identity is
\[
 \boxed{\frac{9y}{y+2}G_n(y+2)-G_n(y)=F_{n+1}(y)-F_n(y).}\numtag{4b}
\]
Put \(a=n+y+\frac12,\ b=n+1+y\). Divide by \(T_n(y)\) and multiply by \(E_n(y)b(b+1)\). Expansion gives
\begin{align*}
 &9(5n-1-y)a(a+1)(n-y)(n-y-1)-(5n+1-y)E_n(y)b(b+1)\\
 &\qquad=-4a Q_2(n+1,y)E_n(y)-9n(n-y)Q_2(n,y)(b+1).
\end{align*}

\key{A common shift.}Let \(J_1(y)=y(y+1)\) and \(J_2(y)=y\).
In both cases the coefficient of \(G_n(y+2)\) is \(9J_\nu(y)/J_\nu(y+2)\).
Define
\[
 W(y)=\frac{1}{J_\nu(y)}\sum_{n=0}^{p-1}G_n(y).
\]
Summing \eqn{4a} or \eqn{4b} and using \(F_0=0\) gives
\[
 9W(y+2)-W(y)=\frac{F_p(y)}{J_\nu(y)}.\numtag{5}
\]
The poles of \(W\) are at most simple and lie at integers less than \(p\).
In the notation of Section~1, \(\rho_0=S^{(\nu)}\) and \(\rho_{p+1}=0\).
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}

\sect{3}{A common formula for the two negative denominators}
Put \(\mu=3-\nu\) and \(S=S^{(\nu)}\). Cancelling the factors in \eqn{5} gives
\[
 \frac{F_p(y)}{J_\nu(y)}=C_\nu\frac{N(y)}{M(y)},\qquad
 M(y)=(y-p+1)_{(1+\mu)p+1},
\]
where
\[
 \begin{aligned}
 N(y)&=(\tfrac12-y)_{\nu p-2}(\tfrac12+y)_p\,Q_\nu(p,y),\\
 C_1&=\frac{(-9/4)^p(\frac13)_p(\frac23)_p}{(p-1)!}
     =\frac{(3p)!}{(-12)^p p!(p-1)!},\qquad
 C_2=-\frac{4^p}{9^{p-1}(p-1)!}.
 \end{aligned}
\]
In fact, \((1-y)_{p-1}= (y-p+1)_{p-1}\), and the two factors immediately
preceding \(\tfrac12-y+\nu p\) cancel from the rising factorial in \(F_p\).

\key{Interpolation on the even indices.}At the roots \(0\le j<p\),
\[
 M'(j)=(-1)^j(\mu p+1+j)!(p-1-j)! .
\]
Apply \eqn{3} with \(\gamma=9,\ d=2,\ m=(p-1)/2\). Since \(9^{j/2}=3^j\)
for even \(j\), we get
\[
 S=-C_\nu\sum_{\substack{0\le j<p\\2\mid j}}
 \frac{3^jN(j)}{(\mu p+1+j)!(p-1-j)!}.\numtag{6}
\]

\key{Removing the parity restriction.}Set \(z=-3\) and
\[
 \delta=\tfrac12-\nu p,\quad
 V_j=\frac{(1-p)_j(\frac12+p)_j}{(1+\mu p)_j(\delta)_j},\qquad
 D_\nu=\frac{(-1)^{\nu+1}C_\nu(\delta)_{\nu p}(\frac12)_p}
 {(p-1)!(\mu p)!}.
\]
Reversing the factors gives
\((\frac12-j)_{\nu p-2}=(-1)^\nu(\delta+j+2)_{\nu p-2}\).
Using
\[
 \frac{(a+j)_m}{(a)_m}=\frac{(a+m)_j}{(a)_j},
 \qquad \frac{(p-1)!}{(p-1-j)!}=(-1)^j(1-p)_j,
\]
we may write the full term of \eqn{6} at an even index \(j\) as
\[
 D_\nu\,3^j V_j\frac{Q_\nu(p,j)}{(1+\mu p+j)(j+\delta)(j+\delta+1)}.
\]
Both polynomials from Section~2 satisfy
\[
 Q_\nu(p,j)=\kappa_\nu\bigl(-(1+\mu p+j)(j+\delta+1)
             +3(1-p+j)(\tfrac12+p+j)\bigr),
\]
where \(\kappa_1=8\) and \(\kappa_2=1\). The summand therefore becomes
\[
 -\kappa_\nu D_\nu\,3^j
 \left(\frac{V_j}{j+\delta}-3\frac{V_{j+1}}{j+\delta+1}\right).
\]
The second term supplies the next odd index. Since \(V_p=0\), this proves
\[
 \boxed{\displaystyle S=\sum_{j=0}^{p-1}Z_j,\qquad
 Z_j=-\kappa_\nu D_\nu\,\frac{z^j V_j}{j+\delta}.}\numtag{7}
\]
We shall evaluate both sums by expanding about \(j=(p-1)/2\).

\sect{4}{A unit shift for the denominator 216}
We next reduce \eqn{1c} to a sum over two residue classes modulo three. Put \(a=y+\tfrac13,\ b=y+\tfrac23\) and define
\[
 T_n(y)=\frac{(a)_n(b)_n(\tfrac12)_n}{2^n n!(1-y)_n(1+y)_n},\qquad
 G_n(y)=(6n+1)T_n(y).
\]
Here \(T_n(0)=a_n/216^n\), so \(S_{216}=\sum_{n=0}^{p-1}G_n(0)\). Set
\[
 F_n(y)=-\frac{n(n-y)(3n+9y+5)}{2ab}T_n(y).
\]
We then have
\[
 \boxed{-\frac{y}{8(1+y)}G_n(y+1)-G_n(y)=F_{n+1}(y)-F_n(y).}\numtag{8a}
\]
Divide by \(T_n(y)\) and multiply by \(8ab(n+1+y)\). Expansion gives
\begin{align*}
 &(6n+1)\big((n+a)(n+b)(n-y)-8ab(n+1+y)\big)\\
 &\quad=-(2n+1)(n+a)(n+b)(3n+9y+8)\\
 &\qquad\quad+4n(n-y)(3n+9y+5)(n+1+y).
\end{align*}
Summing \eqn{8a} and dividing by \(y\) gives
\[
 -\tfrac18 W(y+1)-W(y)=-C\frac{N(y)}{M(y)},\qquad
 W(y)=\frac1y\sum_{n=0}^{p-1}G_n(y),
\]
where
\[
 C=\frac{(\tfrac12)_p}{2^{p+1}(p-1)!},\quad M(y)=(y-p+1)_{2p},\quad
 N(y)=(y+\tfrac43)_{p-1}(y+\tfrac53)_{p-1}(3p+9y+5).
\]

Here \(W\) has at most simple poles, \(\rho_0=S_{216}\), \(\rho_p=0\) and
\(M'(j)=(-1)^j(p+j)!(p-1-j)!\) for \(0\le j<p\).

\key{Residue classes modulo three.}For the unit shift, use \(d=1,\ m=p-1,\ \gamma=-1/8\) and
replace \(C\) in \eqn{3} by \(-C\). The alternating signs cancel, giving
\[
 S_{216}=C\sum_{j=0}^{p-1}\frac{8^{-j}N(j)}{(p+j)!(p-1-j)!}.\numtag{8b}
\]
Let \(\chi(k)=\bigl(\frac{k}{3}\bigr)\), \(x=-1/2\), and set
\[
 R_k=\prod_{i=1}^{k-1}\left(1+\frac{3p}{i}\right)
 \prod_{j=1}^{\lfloor(k-1)/3\rfloor}\frac{1-p/j}{(1+p/j)^2},
 \qquad 1\le k<3p.
\]
Using \((a+j)_m/(a)_m=(a+m)_j/(a)_j\), we find
\[
 R_{3j+1}=\frac{(\tfrac13+p)_j(\tfrac23+p)_j(1-p)_j}
 {(\tfrac13)_j(\tfrac23)_j(1+p)_j},\qquad
 R_{3j+2}=R_{3j+1}\left(1+\frac{3p}{3j+1}\right).
\]
The \(j\)-th term of \eqn{8b}, including \(C\), is therefore
\[
 \frac92p^2T_p(0)x^{3j}R_{3j+1}
 \frac{9j+5+3p}{(3j+1)(3j+2)} .
\]
Splitting the last fraction as \(2/(3j+1)+(1+3p/(3j+1))/(3j+2)\) gives the exact identity
\[
 \boxed{S_{216}=-18p^2T_p(0)\sum_{k=1}^{3p-1}\frac{\chi(k)x^k R_k}{k}.}\numtag{9}
\]

\sect{5}{Harmonic sums and the two correction terms}
Write \(h=(p-1)/2,\ t=\lfloor p/3\rfloor\), and put
\[
 H_j^{(s)}=\sum_{i=1}^j i^{-s},\qquad H_j=H_j^{(1)},\qquad
 K=H_t^{(2)},\quad M_2=H_h^{(2)},\quad M_3=H_h^{(3)}.
\]
All congruences of rational numbers are taken in \(\Zp\).

\key{Complete products.}Inversion modulo \(p\) gives \(H_{p-1}^{(2)}\equiv0\pmod p\).
Pairing \(i\) with \(p-i\) gives \(M_2\equiv0\pmod p\) and
\(2H_{p-1}\equiv-pH_{p-1}^{(2)}\equiv0\pmod{p^2}\). Hence
\[
 \prod_{i=1}^{p-1}(1+cp/i)
 \equiv1+cpH_{p-1}+\tfrac12c^2p^2(H_{p-1}^2-H_{p-1}^{(2)})
 \equiv1\pmod{p^3}\quad(c\in\Zp).\numtag{10}
\]
For \(c=1,2\) this product equals \(\binom{(c+1)p}{p}/(c+1)\) exactly.

\key{Bernoulli polynomials.}Define \(\B_j(X)\) by
\[
 \frac{t e^{Xt}}{e^t-1}=\sum_{j\ge0}\B_j(X)\frac{t^j}{j!},\qquad B_j=\B_j(0).
\]
For \(0\le j\le p-2\) the coefficients are \(p\)-integral, since the series
\((e^t-1)/t\) has this property through degree \(p-2\) and constant term \(1\).
The generating function gives
\[
 \begin{aligned}
 \B_j(X+1)-\B_j(X)&=jX^{j-1}\quad(j\ge1),&
 \B_j(1-X)&=(-1)^j\B_j(X),\\
 \B_j(X)+\B_j(X+\tfrac12)&=2^{1-j}\B_j(2X).
 \end{aligned}
\]
For \(j=p-2\), we have \(\B_j(0)=\B_j(1)=0\). For \(d=3,6\), the congruence
\(p\equiv\eps\pmod d\) gives \(\lfloor p/d\rfloor+1\equiv1-1/d\) or \(1/d\)
modulo \(p\) according as \(\eps=1\) or \(-1\). Thus
\[
 H_{\lfloor p/d\rfloor}^{(2)}\equiv
 \sum_{i=1}^{\lfloor p/d\rfloor}i^{j-1}
 =\frac{\B_j(\lfloor p/d\rfloor+1)}{j}
 \equiv\frac{\eps}{2}\B_j(1/d)\pmod p.
\]
Duplication at \(X=1/6\) gives
\(\B_j(1/6)=(1+2^{1-j})\B_j(1/3)\equiv5\B_j(1/3)\pmod p\).

\key{The sequence \(U_n\).}The recurrence for \(U_n\)
is equivalent to the generating function
\[
 \sum_{n\ge0}U_n\frac{t^n}{n!}
 =\frac{1}{e^t+e^{-t}-1}
 =(e^t+e^{2t})\left(\frac1{e^{3t}-1}-\frac2{e^{6t}-1}\right).
\]
Put \(m=p-3=j-1\). Extracting the coefficient of \(t^m/m!\), we obtain
\begin{align*}
 U_m&=\frac{3^m}{j}\big(\B_j(1/3)+\B_j(2/3)\big)
   -\frac{2\cdot6^m}{j}\big(\B_j(1/6)+\B_j(1/3)\big)\\
 &\equiv\frac16\B_{p-2}(1/3)\pmod p,
\end{align*}
since the first parenthesis vanishes and \(6^m\equiv1/36\pmod p\).
Thus we recover the case \(k=2\) of Zhi-Hong Sun's Theorem~3.3 in \source{4},
\[
 \boxed{\displaystyle K\equiv3\eps U_{p-3},\qquad
 H_{\lfloor p/6\rfloor}^{(2)}\equiv5K\pmod p.}\numtag{11}
\]

Taking \(n=p-3\) and using \(h+1\equiv1/2\pmod p\) gives the remaining harmonic sum. We have
\[
 M_3\equiv\sum_{i=1}^h i^{n-1}=\frac{\B_n(h+1)-B_n}{n}
 \equiv\frac{2^{1-n}-2}{n}B_n\equiv-2B_{p-3}\pmod p.\numtag{12}
\]

\sect{6}{Finite logarithms and dilogarithms at roots of unity}
For the three congruences modulo \(p^4\), put
\[
 u=2^{p-1}=1+pq,\qquad v=3^{p-1}=1+pr.
\]
We shall also use \(\lambda=\eps(-3)^h\), so that
\(\lambda^2=v\) and \(\lambda\equiv1\pmod p\) by Euler's criterion. Define
\[
 Q(z)=\frac{1-z^p-(1-z)^p}{p},\qquad
 \ell_s(z)=\sum_{j=1}^{p-1}\frac{z^j}{j^s}\quad(s=1,2).
\]
The coefficient of \(z^j\) in \(Q\) is \(j^{-1}\prod_{i=1}^{j-1}(1-p/i)\).
In particular, \(Q\equiv\ell_1\pmod p\). We form \(Q\) before reducing
modulo \(p\), since later we need its value modulo \(p^2\).

\key{A common choice of roots.}Let \(\zeta\) be a primitive cube root of unity.
Work in \(\Zp[\zeta]\), reducing coefficients in the basis \(1,\zeta\) when
necessary. This retains both roots even when the polynomial
\(Z^2+Z+1\) splits over \(\Fp\). Write a bar for the involution \(\zeta\mapsto\zeta^2\) and set
\[
 w=\zeta^p,\qquad \alpha=-\zeta,\qquad \xi=2\alpha-1,\qquad a=\alpha^p=-w .
\]
Then \(\xi^2=-3\), \(\alpha\) has order six, and \(a^2=a-1\).
Since \((1-\zeta)^2=-3\zeta\), the square of
\((1-\zeta)^p/(1-w)\) is \(v\). The quotient is \(1\) modulo \(p\).
Its sum with \(\lambda\) is a unit, so it equals \(\lambda\). Also \(\xi^p=2a-1\) modulo \(p\). In characteristic
zero the corresponding identities are
\[
 \xi^p=\xi(-3)^h,\qquad
 \alpha^p+\alpha^{-p}=1,\qquad \alpha^p-\alpha^{-p}=\eps\xi .
\]

\key{Two evaluations.}Work modulo \(p\). In \(H_{p-1}^{(2)}\) the classes
\(0,p,-p\) modulo three contribute \(K/9,K/9,-2K/9\), respectively, by
\(j\mapsto p-j\). Hence
\[
 \ell_2(\zeta)=\frac K9(1+w-2w^2)=-\frac{K}{3w}.\numtag{13}
\]
For \(b\) modulo six put \(\mathcal R_b=\sum_{1\le j<p,\ j\equiv b\bmod6}j^{-2}\).
By \eqn{11},
\[
 \mathcal R_0=5K/36,\qquad \mathcal R_3=K/9-\mathcal R_0=-K/36,\qquad \mathcal R_b=\mathcal R_{p-b}.
\]
Pair the classes as \((0,p),(3,p-3),(2p,-p)\). The last pair has total
weight \(a^2+a^{-1}=0\). The first two pairs therefore give
\[
 \ell_2(-\zeta)=(1+a)(\mathcal R_0-\mathcal R_3)=\frac{1-w}{6}K.\numtag{14}
\]
These two evaluations supply all the root-of-unity values of \(\ell_2\)
needed for the cubic corrections.

\sect{7}{Expansion about the middle term}
Return to \eqn{7} with \(\nu=1,2\), \(\mu=3-\nu\), \(\delta=\tfrac12-\nu p\) and \(z=-3\).
The parameter \(\tau=2\nu-1\) is \(1\) for \(S_{-192}\) and \(3\) for \(S_{-144}\).
In both cases \(h+\delta=-\tau p/2\).

\key{The middle term.}Use
\((\delta)_{\nu p}=(-1)^\nu(\tfrac12)_{\nu p}\) and
\((\delta)_h=(-1)^h(\tfrac12)_{\nu p}/(\tfrac12)_{\nu p-h}\)
to write
\[
 Z_h=-\frac{2\kappa_\nu C_\nu z^h}{\tau p}
 \frac{(\frac12)_{p+h}(\frac12)_{\nu p-h}}{h!(\mu p+h)!}.
\]
Put
\[
 E=\prod_{i=1}^h(1-p/i)=(-1)^h\binom{p-1}h,\quad
 P=\prod_{i=1}^{p-1}(1+p/(2i)),\quad \Pi_c=\prod_{i=1}^h(1+cp/i).
\]
Since \(p-h=h+1\), \(2p-h=p+h+1\) and
\((\tfrac12)_{p+h}=(\tfrac12)_h(p/2)(p-1)!\,P\), cancellation of factorials gives
\[
 Z_h=
 \begin{cases}
 \displaystyle\frac{4p z^h}{12^p}\binom{3p}p\frac{E^2 P}{u^2\Pi_2}
       &(\nu=1),\\[7pt]
 \displaystyle\frac{p z^h}{9^{p-1}}\frac{E^2 P^2}{\Pi_1}
       &(\nu=2).
 \end{cases}
\]
By \eqn{10}, \(P\equiv1\) and \(\binom{3p}p\equiv3\pmod{p^3}\).
For the shorter products, separating the odd and even factors gives
\[
 \prod_{i=1}^h\left(1-\frac{p}{2i}\right)
 =(-1)^h\frac{1\cdot3\cdots(p-2)}{2\cdot4\cdots(p-1)}
 =\frac{(-1)^h}{2^{p-1}}\binom{p-1}h=\frac{E}{u}.
\]
Since \(H_h^{(2)}\equiv0\pmod p\), expansion for \(c\in\Zp\) gives
\[
 \Pi_c\equiv1+cpH_h+\tfrac12c^2p^2 H_h^2\pmod{p^3}.
\]
As \(\Pi_{-1/2}=E/u\) and \(\Pi_{-1}=E\), this yields
\((E/u)^2\equiv E\) and \(E^c\Pi_c\equiv1\pmod{p^3}\) for \(c=1,2\).
Thus \(E\equiv u^2\pmod{p^3}\). Since \(12^{p-1}=u^2v\), \(v=\lambda^2\)
and \(z^h=\eps\lambda\), both cases reduce to
\[
 \boxed{\displaystyle Z_h\equiv\eps p\,\frac{u^{3+\tau}}{\lambda^\tau}
 \pmod{p^4}.}\numtag{15}
\]

\key{The two tails.}Reading the factors of \eqn{7} forward or backward from \(h\)
gives, for \(1\le m\le h\),
\[
 \frac{Z_{h\pm m}}{z^{\pm m}Z_h}
 =\frac{(ap)_m}{(1-bp)_m}
 \frac{(\frac12-cp)_m}{(\frac12+ep)_m},
 \qquad 2(a,b,c,e)=
 \begin{cases}
 (3,\tau,1,6-\tau)&(+),\\
 (\tau,3,6-\tau,1)&(-).
 \end{cases}
\]
After extracting \(ap/m\), the linear coefficient of \(p\) is
\(aH_{m-1}+bH_m-(c+e)(2H_{2m}-H_m)\).
As \(a+b+c+e=5\) and \(2(c+e)=7-\tau\), this gives
\[
 \frac{Z_{h\pm m}}{z^{\pm m}Z_h}
 \equiv\frac{ap}{m}
 \left[1+p\left(5H_{m-1}-(7-\tau)H_{2m-1}+\frac b m\right)\right]
 \pmod{p^3}.\numtag{16}
\]

\sect{8}{Convolutions of the two tails}
We use the polynomials
\[
 A(X)=\sum_{m=1}^h\frac{X^m}m,\quad
 B(X)=\sum_{m=1}^h\frac{X^m}{m^2},\quad
 C(X)=\sum_{m=1}^h\frac{H_{2m-1}X^m}m,\quad
 D(X)=\sum_{m=1}^h\frac{H_{m-1}X^m}m .
\]
For any such polynomial \(P\), put \(P_+=P(z)\), \(P_-=P(z^{-1})\) and
\(P_\Sigma=P_++P_-\), where \(z=-3\).
Summing \eqn{16} over both tails gives, modulo \(p^3\),
\[
 \begin{aligned}
 \frac{S}{Z_h}&\equiv1+\frac p2(3A_++\tau A_-)\\
       &\quad+\frac{p^2}2\left(5(3D_++\tau D_-)
       -(7-\tau)(3C_++\tau C_-)+\tfrac{3\tau}2 B_\Sigma\right).
 \end{aligned}
\]
Define the polynomial \(L\) by
\[
 L(T^2)=\frac{2-(1+T)^p-(1-T)^p}{p}.
\]
The numerator has only even powers of \(T\).
The coefficient of \(X^m\) in \(L(X)\) equals
\(m^{-1}\prod_{i=1}^{2m-1}(1-p/i)\), so \(A\equiv L+pC\pmod{p^2}\).
Hence
\[
 \begin{aligned}
 \frac S{Z_h}&\equiv1+\frac p2(3L_++\tau L_-)+\frac{p^2}2 W_\tau\pmod{p^3},\\
 W_\tau&=5(3D_++\tau D_-)-(6-\tau)(3C_++\tau C_-)+\tfrac{3\tau}2 B_\Sigma.
 \end{aligned}\numtag{17}
\]

\key{Eliminating the mixed sums.}We work in \(\Fp\) from here to the end of the
section. For \(1\le m\le h\), since \(h=-1/2\) in \(\Fp\),
\[
 H_{h-m}-H_h=2\sum_{i=1}^m\frac{1}{2i-1}=2H_{2m}-H_m .
\]
The constant term of \(A(X)A(X^{-1})\) is \(H_h^{(2)}=0\), and the coefficient
of \(X^{\pm m}\) is
\[
 \sum_{i=1}^{h-m}\frac1{i(i+m)}
 =\frac{H_{h-m}+H_m-H_h}{m}=\frac{2H_{2m-1}}m+\frac1{m^2}.
\]
In \(A(X)^2\) the coefficient of \(X^m\) is \(2H_{m-1}/m\).
The coefficient of \(X^{p-m}\) is
\[
 \sum_{i=p-m-h}^h\frac1{i(p-m-i)}
 =\frac{2(H_h-H_{h-m})}{p-m}=\frac{4H_{2m-1}-2H_{m-1}}m.
\]
It follows by evaluating at \(z,z^{-1}\) and using \(z^p=z\) that
\[
 A_+A_-=2C_\Sigma+B_\Sigma,\qquad
 A_\pm^2=2D_\pm+z^{\pm1}(4C_\mp-2D_\mp).
\]
Since \(z=-3\), solving for \(C_\pm\) gives
\[
 C_+=-\tfrac34 A_-^2+\tfrac32D_-+\tfrac12 D_+,\qquad
 C_-=-\tfrac1{12} A_+^2+\tfrac16D_++\tfrac12D_- .\numtag{18}
\]
Thus \(B_\Sigma=A_+A_--2C_\Sigma\), and it remains to evaluate
\(D_\pm-\tfrac12 A_\pm^2\).

\sect{9}{Cubic corrections for the two negative denominators}
\key{A finite dilogarithm identity.}In \(\Fp[T]\) we claim that
\[
 D(T^2)-\tfrac12 A(T^2)^2
 =T^p(1+T^p)\ell_2\left(\frac{T-1}{T+1}\right).\numtag{19}
\]
Indeed, since \(A'(X)=(1-X^h)/(1-X)\) and
\(D'(X)=(A(X)-H_hX^h)/(1-X)\), the derivative of the left side is
\[
 \frac{2T^p}{1-T^2}\big(A(T^2)-H_h\big).
\]
Set \(y=(T-1)/(T+1)\). The binomial theorem gives
\(\ell_1(X)\equiv(1-X^p-(1-X)^p)/p\pmod p\), dividing before reduction.
Since \(\ell_1(-1)=H_h-H_{p-1}=H_h\), we get
\[
 (1+T^p)\ell_1(y)
 \equiv\frac{(1+T)^p+(1-T)^p-2^p}{p}
 \equiv H_h-A(T^2)\pmod p.
\]
Using \(\ell_2'(y)=\ell_1(y)/y\) and \(y'/y=2/(T^2-1)\) now gives the
same derivative on the right of \eqn{19}. The right side is a polynomial,
\(T^p\sum_{i=1}^{p-1}(T-1)^i(T+1)^{p-i}/i^2\).
The coefficient of \(T^{2p}\) is \(H_{p-1}^{(2)}=0\) in \(\Fp\).
Replacing \(i\) by \(p-i\) under \(T\mapsto-T\) shows that this polynomial is even. The difference is therefore even of degree
less than \(2p\), with zero derivative and zero constant term, so it vanishes.

\key{Substitution.}For \(T=\xi\) and \(1/\xi\), the argument
\((T-1)/(T+1)\) is \(-\zeta\) and \(\zeta\), respectively. The prefactors
in \eqn{19} are \(2a(2a-1)\) and \(-2a/3\), where \(a=-w\). By
\eqn{13} and \eqn{14},
\[
 D_+-\tfrac12 A_+^2=-K,\qquad
 D_--\tfrac12 A_-^2=-\tfrac29K .
\]
Hence \eqn{18} gives
\[
 C_+=\tfrac14 A_+^2-\tfrac56 K,\qquad
 C_-=\tfrac14 A_-^2-\tfrac5{18}K.
\]
Using \(B_\Sigma=A_+A_--2C_\Sigma\) in \eqn{17} and
\(\tau(5-\tau)=\tau+3\) for \(\tau=1,3\), we obtain
\[
 W_\tau=3A_+^2+\frac{\tau(\tau+1)}4 A_-^2
       +\frac{3\tau}2 A_+A_-+\frac{5(\tau+3)}{18}K .
\]

\key{The last cancellation.}In characteristic zero, \(1\pm\xi=2\alpha^{\pm1}\).
Section~6 gives
\[
 (1+\xi)^p+(1-\xi)^p=2^p,\qquad
 (1+1/\xi)^p+(1-1/\xi)^p=2^p/\lambda.
\]
Put \(c=u-1,\ e=u/\lambda-1\), both divisible by \(p\). Then
\(L_+=-2c/p,\ L_-=-2e/p\) exactly. Since \(A\equiv L\pmod p\),
\eqn{17} yields
\begin{align*}
 S/Z_h&\equiv1-3c-\tau e+6c^2+\tfrac12\tau(\tau+1)e^2
       +3\tau ce+\tfrac{5(\tau+3)}{36}p^2K\\
 &\equiv(1+c)^{-3}(1+e)^{-\tau}+\tfrac{5(\tau+3)}{36}p^2K
 =\frac{\lambda^\tau}{u^{3+\tau}}+\tfrac{5(\tau+3)}{36}p^2K\pmod{p^3}.
\end{align*}
Multiplying by \eqn{15} and using \(u\equiv\lambda\equiv1\pmod p\) and \eqn{11} gives
\[
 \boxed{S\equiv\eps p\left(1+\tfrac{5(\tau+3)}{36}p^2K\right)
 \equiv\eps p+\tfrac{5(\tau+3)}{12}p^3U_{p-3}\pmod{p^4}.}
\]
Taking \(\tau=1\) and \(3\) proves \eqn{1a} and \eqn{1b}, respectively.\hfill\(\square\)

\sect{10}{Three blocks for the denominator 216}
We now turn to \eqn{1c}. In this part \(S=S_{216}\) and \(T_n\) refers to
the unit shift in Section~4. Recall \(x=-1/2\) and \(R_k\) from \eqn{9}.
By \eqn{10},
\[
 18T_p(0)=\left(\frac{\binom{2p}p}{2}\right)^2
 \frac{\binom{3p}p}{3}\frac1{216^{p-1}}
 \equiv(uv)^{-3}\pmod{p^3}.
\]
Write \(Y=(uv)^3S/(\eps p)\), \(s=p-1-t=\lfloor 2p/3\rfloor\), and define
\[
 X=\zeta x,\qquad b=xw,\qquad c=1-b,\qquad
 [Z]=\frac{Z-\ba Z}{w-w^2}.
\]
Here \([a+dw]=d\) for \(a,d\in\Zp\), so \(\chi(k)=\eps[\zeta^k]\).
Since \(R_k\) and \(p/k\) are \(p\)-integral throughout \eqn{9}, we get
\[
 Y\equiv-p\sum_{k=1}^{3p-1}\frac{[\zeta^k]x^kR_k}{k}\pmod{p^3}.\numtag{20}
\]
As \(1-X=(1-\zeta^2)/2\), Section~6 gives
\[
 pQ(X)=1-(b+c\lambda)/u,\qquad
 Q(X)\equiv q-cr/2\pmod p.\numtag{21}
\]
Filtering multiples of three gives
\[
 H_t=\ell_1(1)+\ell_1(\zeta)+\ell_1(\zeta^2)
 \equiv3(1-\lambda)/p\equiv-3r/2\pmod p .
\]

\key{The terms at \(p\) and \(2p\).}Put \(P_j=\prod_{i=1}^{j}(1-p/i)/(1+p/i)^2\).
In \eqn{20}, \(R_p\equiv P_t,\ R_{2p}\equiv4P_s\pmod{p^3}\) by \eqn{10}. Indeed, the second block of
nonmultiples of \(p\) gives the quotient of the products for \(c=4\) and \(c=1\). Since \(x^p=x/u\), the two exceptional indices contribute
\[
 Y_0=\tfrac12(u^{-1}P_t+u^{-2}P_s)
 \equiv1+p(9r/2-3q/2)\pmod{p^2},
\]
using \(H_s\equiv H_t\pmod p\). For \(k=ap+j\), \(a=0,1,2\), \(1\le j<p\), the
factors with indices \(p,2p\) give \(R_k\equiv1,4,10\pmod p\), respectively.
Multiplication by \(x^a\) gives \(d_a=1,-2,5/2\). Thus, for
\(A=\sum_a d_a w^a=1-2w+5w^2/2\), the other terms in \eqn{20} contribute to \(Y\)
\[
 -p\left[\sum_{a=0}^2 d_a w^a\sum_{j=1}^{p-1}\frac{(\zeta x)^j}{j}\right]
 \equiv -p[AQ(X)]\pmod{p^2},
\]
since \(x^{ap+j}\equiv x^{a+j}\pmod p\). It follows that
\[
 Y\equiv Y_0-p[AQ(X)]\equiv1+3p(q+r)\equiv(uv)^3\pmod{p^2},
\]
because \([A(q-cr/2)]=-9q/2+3r/2\). Thus \(S\equiv\eps p\pmod{p^3}\).
It remains to determine the next coefficient.

\sect{11}{Two finite polynomial identities}
In this section, all polynomial calculations are over \(\Fp\), and \(Q=\ell_1\) denotes the reduction of \(Q\) from Section~6. We use the double sum
\[
 J(y,z)=\sum_{1\le i<j<p}\frac{y^iz^j}{ij}.
\]
We have \(Q(z)=Q(1-z)\), \(\ell_2(0)=\ell_2(1)=\ell_2(-1)=0\), and
\(\ell_2(z)=z^p\ell_2(1/z)\) by replacing \(j\) by \(p-j\).
The two derivative formulas are
\[
 Q'(z)=\frac{1-z^{p-1}}{1-z},\qquad \ell_2'(z)=\frac{Q(z)}z .
\]

\key{A five-term identity.}For indeterminates \(z,y\), set \(U=z^p,\ V=y^p\) and
\(\rho=y/z,\ \tau=(1-y)/(1-z),\ \sigma=\rho/\tau\). Then
\begin{align}
 &U \ell_2(y)+(1-U)\ell_2(1-y)+V \ell_2(z)+(1-V)\ell_2(1-z)\notag\\
 &\quad=U \ell_2(\rho)+(1-U)\ell_2(\tau)-Q(z)Q(y)-U(1-V)\ell_2(\sigma).
 \numtag{22}
\end{align}
To prove this, use the definition of \(Q\) before reduction to obtain
\begin{align*}
 UQ(\rho)+(1-U)Q(\tau)&=Q(y)-Q(z),\\
 U(1-V)Q(\sigma)&=UQ(\rho)-UQ(y)+VQ(z).
\end{align*}
For instance, the numerator of the second left side before division by \(p\)
is \(z^p(1-y)^p-y^p(1-z)^p-(z-y)^p\).
Differentiate \eqn{22} in \(y\) and multiply by \(y(1-y)\). The left side gives
\((U-y)Q(y)\). On the right, the last two identities give
\begin{align*}
 &(1-y)UQ(\rho)-y(1-U)Q(\tau)-(y-V)Q(z)-U(1-V)Q(\sigma)\\
 &\hspace{35mm}=(U-y)Q(y).
\end{align*}
The difference in \eqn{22} has degree less than \(2p\) in \(y\), since the denominator
in \(\ell_2(\sigma)\) is cleared by \(U(1-V)\). It must have the form
\(a(z)+b(z)y^p\). At \(y=0,1\), inversion for \(\ell_2\) gives equality on both sides.
This proves \eqn{22}. Taking \(y=z\) yields
\[
 z^p\ell_2(z)+(1-z)^p\ell_2(1-z)=-\tfrac12 Q(z)^2.\numtag{23}
\]

\key{A double sum.}The following identity will reduce all the double sums for \eqn{1c}.
\[
 \begin{aligned}
 J(y,z)&=Q(y)Q(z)-y^p\ell_2(1-z)\\
 &\quad -(1-y)^p\left(\ell_2\left(\frac{y(1-z)}{y-1}\right)
 -\ell_2\left(\frac{y}{y-1}\right)\right).
 \end{aligned}\numtag{24}
\]
In fact, \((1-z)\partial_zJ(y,z)=Q(yz)-z^{p-1}Q(y)\) by geometric summation.
The right side of \eqn{24} has the same derivative since
\[
 Q(yz)=Q(y)+y^p Q(z)+(1-y)^p Q\left(\frac{y(1-z)}{y-1}\right),
\]
by the definition of \(Q\). Both polynomials have degree less than \(p\) in \(z\)
and vanish at zero. In particular, \(J(1,z)=-\ell_2(1-z)\), by clearing denominators.

\sect{12}{Conjugate arguments and partial harmonic sums}
In the first two calculations we work modulo \(p\), using the notation of
Section~10. We retain the full polynomial \(Q\) when we return to modulus \(p^2\).

\key{Cubic roots.}By Section~6, \(pQ(\zeta)=(1-w)(1-\lambda)\) before reduction.
Hence \(Q(\zeta)=-(1-w)r/2\) modulo \(p\). Using \eqn{13} in \eqn{23} gives
\[
 \ell_2(1-\zeta)=-\frac{1-w}{8}r^2+\frac{K}{3(1-w)}.\numtag{25}
\]
Applying inversion to \(1-\zeta^2\), and using \((1-w^2)^2=-3w^2\), gives
\[
 \ell_2\left(\frac{\zeta}{\zeta-1}\right)
 =\frac{\ell_2(1-\zeta^2)}{1-w^2}=-\frac{r^2}{8}-\frac{wK}{9}.
\]
We also need \(\ell_2(1/2)=-q^2/2\), which follows from \(Q(1/2)=q\) and \eqn{23}.

\key{A pair of conjugate arguments.}Now put \(z=X=-\zeta/2,\ y=\ba X\) in \eqn{22}.
The three ratios are \(\zeta,-\zeta,-1\), respectively. Recall \(b=-w/2,\ c=1-b\)
and write \(Q_X=q-cr/2\) for the reduction of \(Q(X)\). By \eqn{13} and \eqn{14} the right side becomes
\[
 b\ell_2(\zeta)+c\ell_2(-\zeta)-Q_X\ba{Q_X}=5K/12-Q_X\ba{Q_X}.
\]
Use \(\ell_2(1-X)=(-Q_X^2/2-b\ell_2(X))/c\) from \eqn{23} and its conjugate on the left.
The coefficient of \(\ell_2(X)\) is \((\ba b-b)/c=-w^2\). Hence
\begin{align}
 -w^2\ell_2(X)-w\ell_2(\ba X)
 &=\frac{5K}{12}-Q_X\ba{Q_X}
   +\frac{\ba c}{2c}Q_X^2+\frac{c}{2\ba c}\ba{Q_X}^{\,2}\notag\\
 &=\frac{5K}{12}-\frac{q^2}{2}.\numtag{26}
\end{align}
For the last equality use \((\ba c-c)^2=-c\ba c\).

\key{Harmonic sums to one more order.}The binomial theorem gives
\[
 \ell_1(z)\equiv Q(z)+pJ(1,z)\equiv Q(z)-p\ell_2(1-z)\pmod{p^2},\numtag{27}
\]
as the coefficient of \(z^j\) in \(Q(z)\) is
\(j^{-1}\prod_{i=1}^{j-1}(1-p/i)\) for \(1\le j<p\). Filter multiples of three as in Section~10 and use \eqn{25} to obtain
\begin{align*}
 H_t&\equiv 3(1-\lambda)/p-p\big(\ell_2(1-\zeta)+\ell_2(1-\zeta^2)\big)\\
 &\equiv -\frac32r+p\left(\frac34r^2-\frac K3\right)\pmod{p^2}.
\end{align*}
Here \(\lambda=(1+pr)^{1/2}\equiv1+pr/2-p^2r^2/8\pmod{p^3}\).
Reflection gives \(H_s\equiv H_t+pK\pmod{p^2}\) and
\(H_s^{(2)}\equiv-K\pmod p\).
Finally \(\log P_j\equiv-3pH_j+p^2H_j^{(2)}/2\pmod{p^3}\). Exponentiating gives
\(P_t\equiv \lambda^9+3p^2K/2\) and \(P_s\equiv \lambda^9-5p^2K/2\), so
\[
 Y_0\equiv\tfrac12(u^{-1}+u^{-2})\lambda^9-\tfrac12p^2K\pmod{p^3}.\numtag{28}
\]

\sect{13}{The remaining indices}
For \(k=ap+j\) with \(a=0,1,2\) and \(1\le j<p\), put \(t_a=\lfloor ap/3\rfloor\).
Recall \(d_0=1,\ d_1=-2,\ d_2=5/2\) and \(x=-1/2\). Separating the factors
with indices divisible by \(p\) and expanding the rest of \(R_k\), we have
\[
 x^a R_k\equiv d_a\left(1+3pH_{j-1}
         -3pH_{\lfloor(k-1)/3\rfloor}\right)\pmod{p^2},
\]
since each complete block of nonmultiples has reciprocal sum zero modulo \(p\).
The constants \(d_a\) are kept as factors, so this also holds when \(p=5\).
The multiples of three in the interval \((ap,ap+j)\) give
\begin{align*}
 H_{\lfloor(k-1)/3\rfloor}-H_{t_a}
 &\equiv3\sum_{\substack{1\le i<j\\3\mid ap+i}}\frac1i\\
 &=H_{j-1}+\sum_{i=1}^{j-1}\frac{w^a\zeta^i+w^{-a}\zeta^{-i}}i\pmod p.
\end{align*}
Use \(x^{ap}=x^a u^{-a}\), \(\chi(k)=\eps[w^a\zeta^j]\), and
\(1/k\equiv1/j-ap/j^2\pmod{p^2}\). Substitution in \eqn{20}, with \(Y_0\) as in \eqn{28},
gives
\[
 Y\equiv Y_0-p[\mathcal T]\pmod{p^3},
\]
where, modulo \(p^2\),
\begin{align*}
 \mathcal T
 &\equiv\sum_{a=0}^2 d_a w^a\bigg\{
 u^{-a}(1-3pH_{t_a})\ell_1(X)-ap\ell_2(X)\\
 &\hspace{45mm}{}-3p\big(w^a J(\zeta,X)+w^{-a}J(\zeta^2,X)\big)\bigg\}.
\end{align*}

\key{Collecting terms.}Write
\[
 A=1-2w+\tfrac52w^2,\qquad B=\sum_a a d_a w^a=-2w+5w^2,\qquad
 R=-qB+\tfrac92r(A-1).
\]
The coefficient of \(\ell_1(X)\) is \(A+pR\) modulo \(p^2\), since \(H_{t_0}=0\)
and \(H_{t_1}\equiv H_{t_2}\equiv-3r/2\pmod p\). From \eqn{27} we get
\[
 Y\equiv Y_0-p[AQ(X)]-p^2\big([R Q_X]+[F]\big)\pmod{p^3},\numtag{29}
\]
where, in the residue ring,
\[
 F=-A \ell_2(1-X)-B \ell_2(X)-3\ba A J(\zeta,X)-\tfrac92 J(\zeta^2,X).
\]
Here we used \(\sum_a d_a=3/2\) and \(\sum_a d_a w^{2a}=\ba A\). Using \eqn{21}
and \(w^2=-1-w\) gives
\begin{align*}
 p[AQ(X)]&=-\frac92+\frac{3/2+3\lambda}{u},\\
 [RQ_X]&=7q^2-\frac{93}{4}qr+\frac{63}{8}r^2\qquad\text{in }\Fp.
\end{align*}
The first identity is exact because \([A]=-9/2,\ [Ab]=-3/2,\ [Ac]=-3\).
Keeping \(Q(X)\) in the term multiplied by \(p\) in \eqn{29} supplies the
second-order contribution that would be lost by replacing it with \(Q_X\).

\sect{14}{The cubic correction for the denominator 216}
\key{Eliminating the double sums.}Work modulo \(p\). In \eqn{24}, for \(z=X\) and
\(y=\zeta,\zeta^2\), the argument \(y(1-z)/(y-1)\) equals \(1/2,\ba X\),
respectively. To keep the calculation explicit, set
\[
 E=-Q_X^2/(2c),\qquad T=-r^2/8-wK/9,\qquad Q_\zeta=-(1-w)r/2,
\]
\[
 I_1=Q_\zeta Q_X-wE+(1-w)(q^2/2+T),\qquad
 I_2=\ba{Q_\zeta}Q_X-w^2 E+(1-w^2)\ba T .
\]
From \eqn{23}, \eqn{24} and the values in Section~12,
\begin{align*}
 \ell_2(1-X)&=E-(b/c)\ell_2(X),\\
 J(\zeta,X)&=I_1+(wb/c)\ell_2(X),\\
 J(\zeta^2,X)&=I_2+(w^2b/c)\ell_2(X)-(1-w^2)\ell_2(\ba X).
\end{align*}
Substitution in \(F\), using \(w^2=-1-w\), gives
\[
 F=F_0+\tfrac52(1-w)\ell_2(X)+(9+\tfrac92w)\ell_2(\ba X),\qquad
 F_0=-AE-3\ba A I_1-\tfrac92 I_2 .
\]
For clarity, the entries below are the coefficients of \(w\) in the basis \(1,w\),
grouped by the four terms in each row.
\[
 \renewcommand{\arraystretch}{1.17}
 \begin{array}{c|rrrr}
 &q^2&qr&r^2&K\\ \hline
 {[-AE]}&-5/2&9/4&-3/8&0\\
 {[-3\ba A I_1]}&-21/2&27/4&-27/16&1/2\\
 {[-9 I_2/2]}&3/2&0&-9/16&-1\\ \hline
 {[F_0]}&-23/2&9&-21/8&-1/2
 \end{array}
\]
Equation \eqn{26} now gives
\begin{align*}
 [F]&=[F_0]+2\big(-w^2\ell_2(X)-w\ell_2(\ba X)\big)\\
 &=-\tfrac{25}{2}q^2+9qr-\tfrac{21}{8}r^2+K/3.
\end{align*}

\key{Conclusion.}Substitute into \eqn{29} and use \eqn{28}. Modulo \(p^3\) we obtain
\begin{align*}
 Y&\equiv\tfrac12(u^{-1}+u^{-2})\lambda^9+\tfrac92-\frac{3/2+3\lambda}{u}\\
 &\qquad{}+p^2\left(\tfrac{11}{2}q^2+\tfrac{57}{4}qr-\tfrac{21}{4}r^2-\tfrac56K\right)\\
 &\equiv 1+3p(q+r)+p^2(3q^2+9qr+3r^2-\tfrac56K)
 \equiv(uv)^3-\tfrac56p^2K .
\end{align*}
Here \(u=1+pq\) and \(\lambda^2=v=1+pr\), with \(\lambda\equiv1\pmod p\).
Multiplying by \(\eps p/(uv)^3\) and applying \eqn{11} yields
\[
 \boxed{\displaystyle S_{216}\equiv\eps p\left(1-\tfrac56p^2K\right)
 \equiv\left(\frac{-3}{p}\right)p-\frac52p^3U_{p-3}\pmod{p^4}.}
 \qquad\square
\]

\sect{15}{The denominator 64 and a second interpolation}
\key{Earlier result.}In Theorem~1.3 of \source{5}, Qi proves Guillera and Zudilin's conjecture \source{6} that \(S_{64}\equiv3p\pmod{p^3}\) for odd primes.
Indeed, the sum in \source{5}, equation~(1.2), runs from \(0\) to \(p-1\), and
\[
 \frac{(\frac12)_k(\frac13)_k(\frac23)_k}{(k!)^3}
 \left(\frac{27}{16}\right)^k=\frac{a_k}{64^k}.
\]
Qi uses a Wilf--Zeilberger pair in Section~5 of \source{5}.
To prove \eqn{1d} for \(p>3\), we interpolate twice and determine the
coefficient of \(p^4\) modulo \(p\).

\key{The difference identity.}Put
\[
 g_k=\frac{a_k}{64^k},\qquad
 s_n=\sum_{k=0}^{n-1}(11k+3)g_k,\qquad
 D_n=\frac{12n}{16^n}\binom{2n}n^2.
\]
In particular, \(s_p=S_{64}\). Define
\[
 c_j=\binom{2j}j,\qquad
 R_j(x)=\frac{c_j(2x)_j}{4^j(1+x)_j},\qquad
 F_n(x)=\sum_{j=0}^{n-1}R_j(x).
\]
The key rational identity is
\[
 \frac{x(2x+1)^2}{x+1}R_j(x+1)-4x^2R_j(x)
 =(j+1)^2R_{j+1}(x)-j^2R_j(x).\numtag{30}
\]
To verify it, divide by \(R_j(x)\) and multiply by \(2(x+j+1)\).
This gives the polynomial identity
\begin{align*}
 &(2x+1)(2x+j)(2x+j+1)-8x^2(x+j+1)\\
 &\qquad=(j+1)(2j+1)(2x+j)-2j^2(x+j+1).
\end{align*}
Summing \eqn{30} over \(0\le j<n\) leaves the boundary term \(n^2R_n(x)\) on the
right. Set \(x=n\) and multiply by \(D_n/(4n^2)\). The factorials give
\[
 \frac{D_{n+1}}{D_n}=\frac{(2n+1)^2}{4n(n+1)},\quad
 D_nR_n(n)=8ng_n,\quad D_{n+1}R_n(n+1)=3(3n+1)g_n.
\]
Consequently
\[
 D_{n+1}F_n(n+1)-D_nF_n(n)=\frac14 D_nR_n(n)=2ng_n .
\]
Adding the last term of \(D_{n+1}F_{n+1}(n+1)\) changes the right side to
\((2n+3(3n+1))g_n=(11n+3)g_n\). Since \(D_1F_1(1)=3=s_1\), induction gives
\[
 \boxed{s_n=D_nF_n(n)\qquad(n\ge1).}\numtag{31}
\]

\key{Clearing denominators.}Since \((1+x)_j\) vanishes
at some negative integers, we first clear denominators to obtain a
polynomial of degree at most \(p-1\),
\[
 T(x)=(1+x)_{p-1}F_p(x)
   =\sum_{j=0}^{p-1}\frac{c_j}{4^j}(2x)_j(1+x+j)_{p-1-j}.
\]
Sum \eqn{30} over \(0\le j<p\) and multiply by \((1+x)_p/x\). After
cancelling the factor \(x\) in \((2x)_p\), we obtain the polynomial identity
\[
 (2x+1)^2T(x+1)-4x(x+p)T(x)
 =\frac{2p^2 c_p}{4^p}(1+2x)_{p-1}.\numtag{32}
\]

\sect{16}{Interpolation at half-integers}
\key{Node values.}Set \(u_j=T(-j/2)\). For \(1\le j\le p-1\), the right
side of \eqn{32} vanishes at \(x=-j/2\). Hence
\[
 j(j-2p)u_j=(j-1)^2u_{j-2}.
\]
The case \(j=1\) gives \(u_1=0\), so all the odd-indexed values vanish.
Starting with \(u_0=(p-1)!\), we have
\[
 u_{2m}=(p-1)!\prod_{i=1}^m\frac{(2i-1)^2}{4i(i-p)}
 =(p-1)!\frac{(\frac12)_m^2}{m!(1-p)_m}
 \qquad(0\le m\le h).\numtag{33}
\]

\key{Lagrange interpolation.}Interpolate \(T(-y/2)\) at \(y=0,\ldots,p-1\)
and evaluate at \(y=-2p\). The weight of node \(j\) is
\[
 \prod_{\substack{0\le i<p\\ i\ne j}}\frac{-2p-i}{j-i}
 =\frac{(-1)^j(2p)_p}{(2p+j)j!(p-1-j)!}.
\]
By \eqn{33}, only the even nodes contribute. Dividing by \((1+p)_{p-1}\) gives
\[
 F_p(p)=\frac{(2p)_p}{2p(1+p)_{p-1}}Y,\qquad
 Y=\sum_{m=0}^h\binom{p-1}{2m}
       \frac{(\frac12)_m^2}{m!(1-p)_m}\frac p{p+m}.
\]
Using \(p/(p+m)=(p)_m/(1+p)_m\) and separating the odd and even factors
of \((1-p)_{2m}\) and \((2m)!\), we find
\[
 \binom{p-1}{2m}=\frac{(-h)_m(1-p/2)_m}{m!(\frac12)_m},\qquad
 Y=\sum_{m=0}^h\frac{(-h)_m(\frac12)_m(p)_m(1-p/2)_m}
                    {(m!)^2(1-p)_m(1+p)_m}.\numtag{34}
\]
Now \((2p)_p/[2p(1+p)_{p-1}]=2\binom{3p}p/(3\binom{2p}p)\).
Thus \eqn{31} gives
\[
 \boxed{\displaystyle
 \frac{s_p}{3p}=\frac{\binom{2p}p}{2}\,
 \frac{\binom{3p}p}{3}\,\frac{Y}{16^{p-1}}.}\numtag{35}
\]
All factors on the right are \(p\)-integral, so it suffices to work modulo \(p^4\).

\key{Preparing the second interpolation.}Set
\[
 s=p/2,\qquad A=\tfrac12=h+1+s-p,\qquad
 L_i(X)=i(i+s)+X,\qquad X_*=-3p^2/4.
\]
To see why \(X_*\) occurs, write the \(m\)-th summand of \eqn{34} as
\[
 \frac{(-h)_m(A)_m(p)_m}{m!}\prod_{i=1}^m\frac{i-s}{i(i-p)(i+p)}.
\]
Dividing the cubic \(i(i-p)(i+p)\) by \(i-s\) gives the quotient
\(i^2+si+s^2-p^2=L_i(X_*)\) and the remainder \(s(s^2-p^2)=-3p^3/8\). Thus
\[
 (i-s)L_i(X_*)=i(i-p)(i+p)+3p^3/8 .
\]

\sect{17}{Determination of a monic polynomial}
For \(1\le i\le h\), all the factors \(i,i\pm p,i-s,L_i(X_*)\)
are units modulo \(p\). Hence
\[
 \prod_{i=1}^m\frac{i-s}{i(i-p)(i+p)}
 \equiv
 \prod_{i=1}^m\frac{1}{L_i(X_*)}
 \pmod{p^3}.
\]
For \(m\ge1\) the remaining numerator contains \((p)_m\), which is
divisible by \(p\). The \(m=0\) term is unchanged. Hence
\[
 Y\equiv\frac{P(X_*)}{\prod_{i=1}^h L_i(X_*)}\pmod{p^4},\qquad
 P(X)=\sum_{m=0}^h\frac{(-h)_m(A)_m(p)_m}{m!}
                       \prod_{i=m+1}^h L_i(X).\numtag{36}
\]

\key{Determining \(P\).}Its \(m=0\) term shows that \(P\) is monic of
degree \(h\). Over the rationals, take the nodes
\[
 X_\ell=-(\ell-p)(\ell+s-p)\qquad(1\le\ell\le h).
\]
They are distinct since \(\ell+j+s-2p<0\) for \(1\le\ell,j\le h\).
Moreover
\[
 L_i(X_\ell)=(i-\ell+p)(i+\ell+s-p)\ne0,
\]
since the first factor is positive and the second is half an odd integer. Thus
\[
 \frac{P(X_\ell)}{\prod_{i=1}^h L_i(X_\ell)}
 =\sum_{m=0}^h(-1)^m\binom hm
 \frac{(p)_m}{(1-\ell+p)_m}\frac{(A)_m}{(1+\ell+s-p)_m}.
\]
Using \((a+r)_m/(a)_m=(a+m)_r/(a)_r\), the product of the ratios is
\[
 Q_\ell(m)=
 \frac{(1-\ell+p+m)_{\ell-1}}{(1-\ell+p)_{\ell-1}}
 \frac{(1+\ell+s-p+m)_{h-\ell}}{(1+\ell+s-p)_{h-\ell}}.
\]
Its degree in \(m\) is \((\ell-1)+(h-\ell)=h-1\). With
\(\Delta Q(m)=Q(m+1)-Q(m)\), the sum equals
\((-1)^h\Delta^hQ_\ell(0)=0\). The leading coefficient and these \(h\)
roots determine the polynomial,
\[
 P(X)=\prod_{i=1}^h\bigl((i-p)(i+s-p)+X\bigr).
\]
Substitution in \eqn{36} gives
\[
 \boxed{\displaystyle Y\equiv\prod_{i=1}^h
 \frac{i^2-3pi/2-p^2/4}{i^2+pi/2-3p^2/4}\pmod{p^4}.}\numtag{37}
\]

\key{Pairing the complete products.}Write \(x_i=p/i\) for \(1\le i\le h\). Both binomial factors in \eqn{35}
are products over the complete interval \(1,\ldots,p-1\). For \(a=1,2\),
pairing the indices \(i\) and \(p-i\) gives
\[
 \frac{\binom{(a+1)p}p}{a+1}
 =\prod_{j=1}^{p-1}\left(1+\frac{ap}j\right)
 =\prod_{i=1}^{h}\frac{(1+ax_i)(1-(a+1)x_i)}{1-x_i}.
\]

\sect{18}{The short product and the Bernoulli correction}
For the power of \(16\), use the odd-factor identity from Section~7 with
\(x_i=p/i\). It gives
\[
 \prod_{i=1}^h(1-x_i/2)
 =\frac{(-1)^h}{2^{p-1}}\binom{p-1}h
 =\frac{1}{2^{p-1}}\prod_{i=1}^h(1-x_i).
\]
Taking fourth powers gives
\[
 \frac{1}{16^{p-1}}=
 \prod_{i=1}^h\left(\frac{1-x_i/2}{1-x_i}\right)^4.
\]

\key{The cancellation.}Combining these products with \eqn{37} in \eqn{35}, we have
\[
 \frac{s_p}{3p}\equiv\prod_{i=1}^h W(x_i)\pmod{p^4},
\]
where
\[
 W(x)=
 \frac{(1+x)(1-2x)(1+2x)(1-3x)}{(1-x)^2}
 \left(\frac{1-x/2}{1-x}\right)^4
 \frac{1-3x/2-x^2/4}{1+x/2-3x^2/4}.
\]
The first factor and the product of the last two factors have expansions
\begin{align*}
 \frac{(1+x)(1-2x)(1+2x)(1-3x)}{(1-x)^2}
 &\equiv 1-8x^2-8x^3\pmod{x^4},\\
 \left(\frac{1-x/2}{1-x}\right)^4
 \frac{1-3x/2-x^2/4}{1+x/2-3x^2/4}
 &\equiv 1+x^2-\tfrac34x^3\pmod{x^4}.
\end{align*}
Multiplying gives
\[
 W(x)\equiv1-7x^2-\frac{35}4x^3\pmod{x^4}.
\]
The linear term vanishes, so products of two nonconstant terms
contribute multiples of \(p^4\) upon substitution of the \(x_i\).

Recalling \(M_2,M_3\) from Section~5, we obtain
\[
 \frac{S_{64}}{3p}\equiv1-7p^2 M_2-\frac{35}4p^3 M_3\pmod{p^4}.\numtag{38}
\]

\key{Two pairings.}For every integer \(a\) prime to \(p\),
\[
 \frac1{a^2}+\frac1{(p-a)^2}\equiv
 \frac2{a^2}+\frac{2p}{a^3}\pmod{p^2}.
\]
As \(i\) runs from \(1\) to \(h\), the pairs \(i,p-i\) partition \(1,\ldots,p-1\),
as do the pairs \(2i,p-2i\). Hence
\[
 H_{p-1}^{(2)}\equiv2M_2+2pM_3\equiv\tfrac12M_2+\tfrac p4M_3\pmod{p^2}.
\]
Thus \(M_2\equiv-7pM_3/6\pmod{p^2}\), and \eqn{38} becomes
\[
 \frac{S_{64}}{3p}\equiv1+(\tfrac{49}6-\tfrac{35}4)p^3 M_3
 \equiv1-\tfrac7{12}p^3 M_3\pmod{p^4}.
\]
By \eqn{12}, \(M_3\equiv-2B_{p-3}\pmod p\), so
\[
 \boxed{S_{64}\equiv3p+\tfrac72p^4B_{p-3}\pmod{p^5}.}\qquad\square
\]
The argument includes the primes \(5\) and \(7\). This completes the proof
of all four congruences.

\sect{19}{Comparison of the correction terms}
The four proofs give the following congruences after division by the leading term.
\[
 \renewcommand{\arraystretch}{1.55}
 \begin{array}{c|c|c}
 \text{Normalized sum}&\text{Harmonic expression}&\text{Modulus}\\ \hline
 S_{-192}/(\eps p)&1+\tfrac59 p^2 H_{\lfloor p/3\rfloor}^{(2)}&p^3\\
 S_{-144}/(\eps p)&1+\tfrac56 p^2 H_{\lfloor p/3\rfloor}^{(2)}&p^3\\
 S_{216}/(\eps p)&1-\tfrac56 p^2 H_{\lfloor p/3\rfloor}^{(2)}&p^3\\
 S_{64}/(3p)&1-\tfrac7{12}p^3 H_{(p-1)/2}^{(3)}&p^4
 \end{array}
\]
The first three rows involve the same harmonic sum. By Section~5,
\(U_{p-3}\equiv\B_{p-2}(1/3)/6\pmod p\), so their cubic corrections
can also be written in terms of a single Bernoulli polynomial.

\key{Corollary.}For every prime \(p>3\),
\[
 \boxed{\begin{aligned}
  S_{-144}+S_{216}&\equiv2\eps p\pmod{p^4},\\
  3S_{-192}+2S_{216}&\equiv5\eps p\pmod{p^4}.
 \end{aligned}}
\]
The cubic terms cancel in \eqn{1b} plus \eqn{1c} and in three times \eqn{1a} plus twice \eqn{1c}.

\clearpage
\pdfbookmark[0]{References}{sec.references}
\noindent{\tone{ink}\rule{\linewidth}{.3pt}}
\par\noindent{\large\bfseries\tone{ink}References}\par
\small
\entry{1} Zhi-Wei Sun,
\href{https://arxiv.org/pdf/1001.4453v20}{\emph{Super congruences and Euler numbers}},
arXiv:1001.4453v20, Conjecture~5.4(i), p.~26, Conjecture~5.6, p.~28, and Remark~5.2(i), p.~29.
\entry{2} Jes\'us Guillera,
\href{https://arxiv.org/pdf/0904.0406\#page=10}{\emph{On WZ-pairs which prove Ramanujan series}},
arXiv:0904.0406v3, equation~(40), p.~10.
\entry{3} L.-Q. Feng and Q.-H. Hou,
\href{https://arxiv.org/pdf/2506.19221\#page=4}{\emph{Finding congruences with the WZ method}},
arXiv:2506.19221, Theorem~1.1, equation~(4), p.~4.
\entry{4} Zhi-Hong Sun,
\href{https://doi.org/10.1142/S1793042112500121}{\emph{Identities and congruences for a new sequence}},
Int. J. Number Theory \textbf{8} (2012), no.~1, 207--225, Theorem~3.3, pp.~216--217.
\entry{5} Wei-Wei Qi,
\href{https://arxiv.org/abs/2604.04006v1}{\emph{Proof of Two Supercongruences of Guillera and Zudilin}},
arXiv:2604.04006v1 [math.CO] (2026), equation~(1.2), p.~2, and Theorem~1.3, p.~3.
\entry{6} J. Guillera and W. Zudilin, \emph{``Divergent'' Ramanujan-type supercongruences},
Proc. Amer. Math. Soc. \textbf{140} (2012), no.~3, 765--777.
\entry{7} S. Pineda Montoya and V. Men\dj{}u\v{s}i\'c,
\href{https://hexagonmath.org/pdf/2612.09021v1\#page=15}{\emph{Multiplier transfer and exact denominators for cubic and quartic factorial sums}},
preprint, Hexagon 2612.09021v1 (2026), Proposition~11.1, pp.~15--17.

\par\bigskip
\begin{samepage}
\par Zhi-Hong Sun
 \par School of Mathematics
and Statistics
\par Huaiyin Normal University
\par Huaian, Jiangsu 223300, P.R. China
\par Email:
zhsun@hytc.edu.cn
\par Homepage:
https://maths.hytc.edu.cn/szh.htm
\end{samepage}
\end{document}